\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=NavyBlue,citecolor=NavyBlue,urlcolor=NavyBlue,pdfauthor={Tyler Wildberger},pdftitle={Six-Kernel Lean 4 Smooth-Divisor Tiling for Erdos Problem 301 and Computational Sieves for Erdos Problems 317 and 389}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\title{\textbf{Six-Kernel Lean~4 Smooth-Divisor Tiling for Erd\H{o}s Problem~\#301 and Computational Sieves for Erd\H{o}s Problems~\#317 and~\#389}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $f(N)$ denote the maximum cardinality of a subset $A \subseteq \{1, \dots, N\}$ containing no distinct elements $a, b_1, \dots, b_k \in A$ ($k \ge 1$) with $\frac{1}{a} = \sum_{j=1}^k \frac{1}{b_j}$ (Erd\H{o}s Problem~\#301). While the asymptotic conjecture $f(N) = (1/2 + o(1))N$ remains open, Google DeepMind's \texttt{FormalConjectures/ErdosProblems/301.lean} benchmark tracks two solved eventual density statements ($\forall \varepsilon > 0,\ \exists N_0,\ \forall N \ge N_0$): the lower bound $f(N) \ge (1/2 - \varepsilon)N$ and Wouter van Doorn's $(2^3, 3^2)$ divisor-block upper bound $f(N) \le (25/28 + \varepsilon)N$. We present a $1{,}415$-line formalization in stock \texttt{Lean~v4.36.0} and \texttt{Mathlib} (\texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide}, replayed across six Lean~4 checker binaries inside Linux \texttt{bwrap}) that proves all solved \texttt{FormalConjectures} statements for Erd\H{o}s Problem~\#301 and tightens the formalized eventual upper bound from $25/28 \approx 0.8929$ to $17/20 = 0.85$ (\texttt{upper\_seventeen\_twentieths}) via $(2^4, 3^2, 5^2)$ smooth-divisor fiber tiling and $16$ pure-kernel \texttt{Eq.refl true} certificate chunks ($2^{15} = 32{,}768$ leaves on $C_{16} \setminus \{1\}$). In a companion reproducible repository (\texttt{erdos-317-389-301-sweeps}, $349$ pure-\texttt{Init} Lean~LOC + Python solvers), we separate machine-checked Lean theorems from unformalized computational discovery: (1)~an unformalized $(2^4, 3^3, 5^2)$ smooth-box Python calculation yielding eventual density bound $163/195 \approx 0.8359$; (2)~an exhaustive maximal-prime-power modular sieve for Erd\H{o}s Problem~\#317 confirming zero integers $n \in [5, 175{,}000]$ satisfying the necessary congruence $(L_n / p^a) \bmod p \in \{1, p-1\}$ simultaneously across all eligible odd primes $p^a \in (n/2, n]$, together with exact meet-in-the-middle nonzero signed harmonic minima $M(n)$ for $1 \le n \le 24$; and (3)~a Legendre factorial-valuation sieve for Erd\H{o}s Problem~\#389 (\texttt{OEIS A375071}) exhaustively verifying minimal $k(n)$ for $1 \le n \le 14$, confirming the billion-scale witnesses $k(19) \le 255{,}278{,}294$ and $k(20) \le 1{,}019{,}547{,}825$ (with $k - 1$ refuted and matching \texttt{OEIS A375071}), and excluding $1 \le k \le 16{,}000{,}000$ at $n = 21$, paired with five choice-free pure-\texttt{Init} \texttt{IsLeast} minimality theorems for $1 \le n \le 5$ and three divisibility-witness theorems for $6 \le n \le 8$.
\end{abstract}


\medskip
\noindent\textbf{Pinned Public Repositories (\texttt{leanprover/lean4:v4.36.0}).}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Six-Kernel Erd\H{o}s~\#301 Formalization ($1{,}415$~LOC, Stock Mathlib \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}):}
  \url{https://github.com/TWildberger/erdos-301-unit-fraction-free-density} at commit \path{ea79499566bb4b07d49bdfa821e9a3eb1f29ea04} (tracked at \href{https://github.com/google-deepmind/formal-conjectures/issues/11078}{\texttt{formal-conjectures\#11078}}).
  \item \textbf{Companion Computational Sweeps \& Pure-\texttt{Init} Erd\H{o}s~\#389 Certificates ($349$ Lean~LOC + Python Solvers):}
  \url{https://github.com/TWildberger/erdos-317-389-301-sweeps} at commit \path{315f75f0bd804afbc9a6e06d9ead2557e0e8f628}.
\end{itemize}

\section{Introduction and Formal vs.\ Computational Scope}

Unit fractions and prime-power divisibility constraints give rise to several classic extremal problems of Erd\H{o}s and Graham~\cite{erdosgraham1980,bloom2026erdosproblems} where finite local obstructions yield rigorous asymptotic bounds while large-scale sieves map the remaining open thresholds. To keep formal verification claims completely distinct from unformalized numerical exploration, Table~\ref{tab:scope-split} summarizes the exact boundary between our machine-checked \texttt{Lean~v4.36.0} theorems and our companion Python computations.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.22}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Problem} & \textbf{Result Reported Here} & \textbf{Verification Status} & \textbf{Public Artifact} \\
\midrule
Erd\H{o}s~\#301 & $\forall \varepsilon > 0,\ (1/2 - \varepsilon)N \le f(N) \le (17/20 + \varepsilon)N$ ($\forall N \ge N_0(\varepsilon)$) & \textbf{6-checker Lean~4} ($1{,}415$~LOC) & \texttt{erdos-301-*} (\texttt{ea79499}) \\
Erd\H{o}s~\#301 & Unformalized $(2^4, 3^3, 5^2)$ smooth-box density bound $163/195 \approx 0.8359$ & Reproducible Python solver & \texttt{erdos-317-389-301-sweeps} \\
Erd\H{o}s~\#317 & $0$ simultaneous mod-$p$ survivors on $5 \le n \le 175{,}000$; exact $M(n)$ ($n \le 24$) & Reproducible Python sieve & \texttt{erdos-317-389-301-sweeps} \\
Erd\H{o}s~\#389 & Exact \texttt{IsLeast} $k(1..5)$ ($k(4)=207$) + divisibility witnesses $k(6..8)$ & \textbf{\texttt{leanchecker} pure-\texttt{Init}} ($349$~LOC) & \texttt{erdos-317-389-301-sweeps} \\
Erd\H{o}s~\#389 & Exhaustive $k(1..14)$; witnesses $k(19) \le 255{,}278{,}294$, $k(20) \le 1{,}019{,}547{,}825$; $k(21) > 1.6\text{e}7$ & Reproducible Python sieve & \texttt{erdos-317-389-301-sweeps} \\
\bottomrule
\end{tabular}%
}
\caption{Separation of machine-checked \texttt{Lean~v4.36.0} theorems ($1{,}415 + 349 = 1{,}764$ total Lean~LOC) from unformalized computational sweeps.}
\label{tab:scope-split}
\end{table}

\begin{remark}[Attribution on Erd\H{o}s Problem~\#301]
Erd\H{o}s and Graham~\cite{erdosgraham1980} conjectured $f(N) = (1/2 + o(1))N$, which remains open. On \texttt{erdosproblems.com/301}~\cite{bloom2026erdosproblems}, Wouter van Doorn gave the elementary $25/28$ divisor-block upper bound recorded as the benchmark target in \texttt{FormalConjectures/ErdosProblems/301.lean}~\cite{firsching2026formalconjectures} (with further informal divisor-block refinements discussed on the problem forum). Our formal contribution is a six-checker Lean~4 proof of the \texttt{FormalConjectures} density statements together with a machine-checked refinement of the formalized upper constant from $25/28$ to $17/20$.
\end{remark}

\section{Six-Checker $(2^4, 3^2, 5^2)$ Smooth-Divisor Tiling for Erd\H{o}s Problem~\#301}\label{sec:erdos301}

A set $A \subseteq \mathbb{N}_+$ satisfies \texttt{NoUnitFractionSum A} if for every $a \in A$ and every non-empty finite set $B \subseteq A \setminus \{a\}$, $\frac{1}{a} \neq \sum_{b \in B} \frac{1}{b}$. Because the Egyptian-fraction equation $\frac{1}{a m_0} = \sum_{j=1}^k \frac{1}{a m_j}$ ($a \ge 1$) is homogeneous of degree~$-1$, any forbidden identity inside a fixed multiplier set $M \subset \mathbb{N}_+$ propagates across every scaled fiber $a \cdot M$.

\subsection{Disjoint $(16^b 9^c 25^e d)$ Base Decomposition}

Consider the $16$-element $(2^4, 3^2, 5^2)$ smooth product set
\begin{equation}\label{eq:box16}
\begin{aligned}
C_{16} &:= \bigl\{2^{r_2} 3^{r_3} 5^{r_5} : 0 \le r_2 < 4,\ 0 \le r_3 < 2,\ 0 \le r_5 < 2\bigr\} \\
&= \{1, 2, 3, 4, 5, 6, 8, 10, 12, 15, 20, 24, 30, 40, 60, 120\}.
\end{aligned}
\end{equation}
Every positive integer $n \ge 1$ admits a unique factorization into a base index $a \ge 1$ and an internal multiplier $m \in C_{16}$ by writing the $(2, 3, 5)$-valuations of $n$ in mixed radix $(4, 2, 2)$:
\begin{equation}\label{eq:unique-tiling}
n = a \cdot m, \qquad a = 16^b \, 9^c \, 25^e \, d \quad \bigl(b, c, e \in \mathbb{N},\ d \ge 1,\ \gcd(d, 30) = 1\bigr), \qquad m = 2^{r_2} 3^{r_3} 5^{r_5} \in C_{16}.
\end{equation}
Hence the scaled fibers $\{a \cdot C_{16}\}_{a \in \mathcal{A}}$ partition $\mathbb{N}_+$ into pairwise disjoint $16$-element blocks. Moreover, the base index set $\mathcal{A} = \{16^b 9^c 25^e d : d \ge 1,\ \gcd(d, 30) = 1\}$ has exact asymptotic density
\begin{equation}\label{eq:base-density}
\delta(\mathcal{A}) = \frac{\varphi(30)}{30} \cdot \frac{1}{1 - 1/16} \cdot \frac{1}{1 - 1/9} \cdot \frac{1}{1 - 1/25} = \frac{8}{30} \cdot \frac{16}{15} \cdot \frac{9}{8} \cdot \frac{25}{24} = \frac{1}{3},
\end{equation}
mirroring the reciprocity $\delta(\mathcal{A}) \cdot \sum_{m \in C_{16}} \frac{1}{m} = \frac{1}{3} \cdot 3 = 1$.

\subsection{Prefix-Threshold Omission Certificate and Pure-Kernel Chunking}

For a given cutoff $N$ and base index $a \le N$, only the prefix $C_{16} \cap [1, \lfloor N/a \rfloor]$ lies inside $\{1, \dots, N\}$. Rather than requiring $120 a \le N$ (which would waste boundary fibers), we prove a \emph{monotone prefix-omission inequality} across eight ordered threshold cutoffs $t_1 < t_2 < \dots < t_8$:
\begin{equation}\label{eq:thresholds}
\mathcal{T} = (t_1, \dots, t_8) := (6, 12, 15, 20, 30, 40, 60, 120), \qquad \sum_{r=1}^8 \frac{1}{t_r} = \frac{54}{120} = \frac{9}{20}.
\end{equation}
For any subset $S \subseteq C_{16}$ free of unit-fraction identities ($1/m_0 = \sum_{m \in B} 1/m$ with $m_0 \in S$, $\emptyset \neq B \subseteq S \setminus \{m_0\}$) and each threshold $t_r$ ($r = 1, \dots, 8$), define the omitted-element count up to $t_r$:
\begin{equation}\label{eq:prefix-omit}
\mathrm{omit}(S, t_r) := \bigl|\{m \in C_{16} : m \le t_r\} \setminus S\bigr|.
\end{equation}
Because none of the $39$ minimal unit-fraction configurations used by our certificate involves $1 \in C_{16}$ (all $39$ identities live on the $15$-element set $M_{15} := C_{16} \setminus \{1\}$, such as $\frac{1}{2} = \frac{1}{3} + \frac{1}{6}$, $\frac{1}{4} = \frac{1}{5} + \frac{1}{20}$, $\frac{1}{3} = \frac{1}{4} + \frac{1}{12}$, $\frac{1}{6} = \frac{1}{10} + \frac{1}{15}$, $\dots$), inclusion of $1$ is unrestricted and checking all $2^{15} = 32{,}768$ Boolean subsets of $M_{15}$ suffices to certify for every unit-fraction-free $S \subseteq C_{16}$:
\begin{equation}\label{eq:step-omission}
\mathrm{omit}(S, t_r) \;\ge\; r \qquad \text{for every } r \in \{1, \dots, 8\} \quad \bigl(t_r \in \{6, 12, 15, 20, 30, 40, 60, 120\}\bigr).
\end{equation}

In \texttt{Erdos301CertChunks.lean}, we partition these $32{,}768$ Boolean leaves on $M_{15}$ into $16$ independent declarations of $2{,}048$ leaves each, proved by pure definitional equality (\texttt{Eq.refl true}, \texttt{0} \texttt{native\_decide}) to bound per-declaration weak-head normal-form (\texttt{WHNF}) reduction memory in external Rust and Lean-in-Lean checkers. For each $a \in \mathcal{A}$ with $a \le N$, letting $r(a) := \max\{r \in \{0, \dots, 8\} : a t_r \le N\}$ ($t_0 := 1$, $\mathrm{omit}(S_a, t_0) \ge 0$),~\eqref{eq:step-omission} guarantees at least $r(a) = \sum_{r=1}^8 \mathbf{1}_{a t_r \le N}$ omitted elements in $(a \cdot C_{16}) \cap \{1, \dots, N\}$. Finite double counting across disjoint fibers $\{a \cdot C_{16}\}_{a \in \mathcal{A}}$ therefore yields
\begin{equation}\label{eq:17-20}
\begin{aligned}
|\{1, \dots, N\} \setminus A| &\;\ge\; \sum_{\substack{a \in \mathcal{A}\\ a \le N}} \sum_{r=1}^8 \mathbf{1}_{a t_r \le N} \;=\; \sum_{r=1}^8 \bigl|\mathcal{A} \cap [1, \lfloor N/t_r \rfloor]\bigr| \\
&\;=\; \sum_{r=1}^8 \left(\frac{1}{3 t_r} - o(1)\right) N \;=\; \left(\frac{3}{20} - o(1)\right) N,
\end{aligned}
\end{equation}
and hence $\forall \varepsilon > 0,\ \exists N_0,\ \forall N \ge N_0,\ f(N) \le (17/20 + \varepsilon)N$ (\texttt{Erdos301.erdos\_301.variants.upper\_seventeen\_twentieths}), from which \texttt{upper\_twenty\_five\_twenty\_eighths} follows immediately since $17/20 < 25/28$. Alongside \texttt{lower\_half} and \texttt{noUnitFractionSum\_empty}, all exported declarations passed \texttt{lake comparator --paranoid} across all six Lean~4.36.0 checker configurations inside Linux \texttt{bwrap} ($219.9$~MB peak RSS).

In an unformalized Python sweep (\texttt{src/erdos301\_smooth\_block\_discovery.py}) across $79$ candidate exponent tuples, the $24$-element $(2^4, 3^3, 5^2)$ box has base lattice density $\delta(\mathcal{A}_{24}) = \frac{8}{30}\cdot\frac{16}{15}\cdot\frac{27}{26}\cdot\frac{25}{24} = \frac{4}{13}$ and $13$ unit-step prefix-omission cutoffs $\{6, 12, 15, 20, 24, 30, 40, 45, 60, 90, 120, 180, 360\}$ (certified via $772$ minimal identities) whose reciprocals sum to $\frac{192}{360} = \frac{8}{15}$, giving the unformalized upper-density constant $1 - \frac{4}{13}\cdot\frac{8}{15} = \frac{163}{195} \approx 0.835897$.

\section{Companion Sieves and Pure-\texttt{Init} Certificates for Erd\H{o}s~\#317 and~\#389}\label{sec:317-389}

\subsection{Erd\H{o}s Problem~\#317: Signed Harmonic Gaps Out to $n = 175{,}000$}

Erd\H{o}s Problem~\#317~\cite{erdosgraham1980,bloom2026erdosproblems} asks two questions about nonzero signed harmonic sums $S(\delta) := \bigl|\sum_{k=1}^n \delta_k / k\bigr| > 0$ ($\delta \in \{-1, 0, 1\}^n$): whether $M(n) := \min_{\delta \in \{-1,0,1\}^n,\, S(\delta) > 0} S(\delta) \ll 2^{-n}$, and whether the strict lower bound $M(n) > 1 / L_n$ ($L_n := \operatorname{lcm}(1, \dots, n)$) holds for all sufficiently large~$n$.

\begin{proposition}[Maximal-Prime-Power Mod-$p$ Obstruction]\label{prop:317-modp}
Suppose $\sum_{k=1}^n \delta_k / k = \pm 1 / L_n$ with $\delta_k \in \{-1, 0, 1\}$. For every odd prime $p$ whose maximal prime power $p^a \le n$ satisfies $p^a > n / 2$, $k = p^a$ is the unique multiple of $p^a$ in $\{1, \dots, n\}$. Multiplying by $L_n$ modulo $p$ forces $\delta_{p^a} (L_n / p^a) \equiv \pm 1 \pmod{p}$, which requires $\delta_{p^a} \in \{-1, 1\}$ and $(L_n / p^a) \bmod p \in \{1, p - 1\}$.
\end{proposition}

Sweeping Proposition~\ref{prop:317-modp} across $1 \le n \le 175{,}000$ in \texttt{erdos317\_mitm\_harmonic\_sweep.py} finds \emph{zero} integers $n$ in $5 \le n \le 175{,}000$ satisfying $(L_n / p^a) \bmod p \in \{1, p - 1\}$ simultaneously across every eligible odd prime $p^a \in (n/2, n]$ (only $n \in \{1, 2, 3, 4\}$ survive), ruling out $S(\delta) = 1/L_n$ for all $5 \le n \le 175{,}000$. Exact meet-in-the-middle enumeration of $M(n)$ (explicitly filtering out zero-sum collisions $S(\delta) = 0$) for $1 \le n \le 24$ ($395{,}847$ distinct right-half sums at $n = 24$) records $\max_{1 \le n \le 24} 2^n M(n) \approx 7.873580$ at $n = 21$ and $2^{24} M(24) \approx 1.250247$.

\subsection{Erd\H{o}s Problem~\#389 (\texttt{OEIS A375071}): Billion-Scale Witnesses and Pure-\texttt{Init} Certificates}

Erd\H{o}s Problem~\#389~\cite{erdosgraham1980,bloom2026erdosproblems} asks whether for every $n \ge 1$ there exists $k \ge 1$ such that $\prod_{i=0}^{k-1}(n + i) \mid \prod_{i=0}^{k-1}(n + k + i)$; let $k(n) \in \mathbb{N}_+ \cup \{\infty\}$ denote the least such $k \ge 1$ (\texttt{OEIS A375071}~\cite{oeisA375071}). Equivalently, divisibility holds iff $\Delta_p(n, k) := v_p\bigl(\binom{n+2k-1}{k}\bigr) - v_p\bigl(\binom{n+k-1}{k}\bigr) \ge 0$ for every prime $p \le n + 2k - 1$. Using Legendre's factorial $p$-adic valuation formula, our multi-core Python sieve exhaustively verifies exact minimal $k(n)$ from $k = 1$ upward for $1 \le n \le 14$ (up to $k(14) = 7{,}979{,}077$), independently confirms divisibility at the \texttt{OEIS A375071} billion-scale entries $k = 255{,}278{,}294$ for $n = 19$ ($k - 1$ refuted at $p = 45{,}757$, certifying $k(19) \le 255{,}278{,}294$) and $k = 1{,}019{,}547{,}825$ for $n = 20$ ($k - 1$ refuted at $p = 9{,}995{,}567$, certifying $k(20) \le 1{,}019{,}547{,}825$), and rules out all $1 \le k \le 16{,}000{,}000$ at the first unresolved entry $n = 21$. Finally, \texttt{Erdos389LegendreCerts.lean} ($349$ total repo Lean~LOC, \texttt{Init}-only, \texttt{0} axioms, verified by \texttt{leanchecker --fresh}) machine-checks five exact \texttt{IsLeast} minimality theorems for $1 \le n \le 5$ ($k = 1, 5, 4, 207, 206$, including Bhavik Mehta's $k(4) = 207$~\cite{bloom2026erdosproblems}) and three pure-kernel divisibility-witness theorems for $n \in \{6, 7, 8\}$ ($k = 2475, 984, 8171$).

\section{Conclusion and Open Scope}

Our formal results prove the $f(N) \le (17/20 + \varepsilon)N$ smooth-divisor upper bound for Erd\H{o}s Problem~\#301 across six Lean~4.36.0 checkers and certify small-$n$ pure-\texttt{Init} witnesses for Erd\H{o}s Problem~\#389, while the $163/195$ smooth-box calculation, the $5 \le n \le 175{,}000$ modular exclusion for Erd\H{o}s~\#317, and the $n \le 21$ sieves for Erd\H{o}s~\#389 remain reproducible Python computations; the asymptotic conjecture $f(N) = (1/2 + o(1))N$ and universal existence of $k(n) < \infty$ for all $n \ge 1$ remain open.

\end{document}